\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=28mm,bottom=29mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{21,65,93}
\usepackage[colorlinks=true,allcolors=linkink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A Noetherian domain of global dimension two and right Krull dimension three},pdfauthor={Riki Kase},pdfsubject={Noncommutative ring theory}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\textit{Global dimension two and right Krull dimension three}\hfil Riki Kase\quad\thepage}%
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup\centering
    {\LARGE\bfseries\@title\par}\vspace{10pt}%
    {\large\@author\par}\vspace{10pt}%
  \endgroup}
\makeatother
\title{A Noetherian domain of global dimension two\\and right Krull dimension three}
\author{Riki Kase}
\date{}
\newcommand{\N}{\mathbb N}
\newcommand{\Kdim}{\operatorname{Kdim}}
\newcommand{\rk}{\operatorname{r.K.dim}}
\newcommand{\rg}{\operatorname{r.gl.dim}}
\newcommand{\Row}{\mathcal R}
\begin{document}
\maketitle

\begin{abstract}
We construct a noncommutative domain $A$, Noetherian on both sides,
of global dimension two and right Krull dimension three in the sense
of Rentschler and Gabriel. Its left Krull dimension is two. This gives
a negative answer to Test Problem~6 (``Krull versus global dimension'')
in the appendix to the second edition of Goodearl and Warfield's
\emph{An Introduction to Noncommutative Noetherian Rings}.
Since the inequality holds for Noetherian rings of global dimension at most one, the global
and right Krull dimensions of our example are the smallest possible.
A directed distance on a triangular grid determines the submodules
of certain cyclic modules and the divisibility conditions on relations
among homogeneous generators. These conditions allow us to prove
projectivity of the relation modules by eliminating one coordinate at
a time. A two-generated nonprojective right ideal gives the lower bound
on global dimension.
\end{abstract}

\begingroup\small
\par
\endgroup

\section{Introduction}
In the appendix to their book, Goodearl and Warfield
\cite[pp.~321--322]{GW} ask in Test Problem~6
(``Krull versus global dimension'') whether
\[
                    \rk R\leq \rg R
\]
for every Noetherian ring $R$ of finite global dimension. Here and throughout,
rings have an identity, Noetherian means both left and right Noetherian,
and $\rk R$ denotes the Rentschler--Gabriel Krull dimension of $R_R$.
The answer is negative.

\begin{theorem}\label{main}
There is a noncommutative Noetherian domain $A$ such that
\[
       \Kdim({}_A A)=2,\qquad \Kdim(A_A)=3,\qquad \rg A=2.
\]
For a suitable two-generated right ideal $I$, the cyclic module $A/I$
has projective dimension two (Proposition~\ref{lower}).
\end{theorem}

On the left, equality holds. Indeed, the left global dimension of $A$
is two by Remark~\ref{leftgl}. Thus $A^{\mathrm{op}}$ gives a counterexample
on the left. The Noetherian ring $A\times A^{\mathrm{op}}$ has global
dimension two and Krull dimension three on both sides. To see this,
split each module by the two central idempotents. Projective resolutions
split componentwise, and Lemma~\ref{bounds} applies to the direct sum
of the two regular summands.

The distinction between one-sided and two-sided Noetherianity matters here. As explained in
\cite[p.~322]{GW}, Jategaonkar \cite[Theorem~4.6]{J} constructed
principal left ideal domains of left global dimension one with
arbitrarily high left Krull dimension. For Noetherian rings of global
dimension at most one the inequality holds. Webber proved the semiprime
case \cite[Theorem~4]{Web}, and Chatters and Hajarnavis
\cite[Theorem~8.21]{CH} give the general case. Hence the smallest
possible global dimension of a counterexample is two, and the smallest
possible right Krull dimension is three.

Roos proved the inequality for rings with a nonnegative filtration
whose associated graded ring is commutative Noetherian of finite
global dimension (see Bj\"ork \cite[\S\S1.4, 1.8]{Bj}, as cited in
\cite[p.~322]{GW}). Other positive cases include Noetherian PI rings
\cite[Theorem~D]{GS} and fully bounded Noetherian rings
\cite[Corollary~3.3]{Teo}. For an Auslander--Gorenstein ring both
Krull dimensions are bounded by the injective dimension
\cite[Corollary~1.3]{ASZ}. We use this last bound in
Remark~\ref{auslander} to show that $A$ fails the Auslander condition.

We adapt the construction of \cite{Kase}, where equality in a triangle
inequality controls the submodules of certain cyclic modules. Here the
distance has a second use. Its translates describe divisibility
conditions on the coefficients of elements of principal right ideals.
The distance in \eqref{distance} has the following useful property.
Among finitely many homogeneous generators we can choose $a_m$ and
$a_j$ so that the intersection of the row for $a_m$ with the sum
of all the other rows equals its intersection with the row for $a_j$.
The same pair works in every coefficient position
(Lemma~\ref{intersection}). This is what allows us to eliminate
one coordinate of a relation at a time.

The main difficulty is to turn such coefficientwise elimination into a
splitting over $A$. A multiplier used to clear denominators must work
simultaneously on the entire relation module. We obtain this uniformity
from right Noetherianity. We then choose the multiplier to be $1$ modulo
a specified prime and use a lift of that prime to correct the error.
This yields a direct proof of projectivity in Section~\ref{elimination}.
We give the construction and the dimension computations in full.
The construction does not address the question for affine algebras.

\section{A domain defined by a directed distance}\label{construction}
Let $\N$ include zero. Order
$\Delta=\{(u,v)\in\N^2:u\le v\}$ coordinatewise and write $o=(0,0)$.
Enumerate it as $\xi_0,\xi_1,\ldots$ by increasing $v$ and, within a
fixed $v$, by decreasing $u$. The first six terms are
\[
 (0,0),\ (1,1),\ (0,1),\ (2,2),\ (1,2),\ (0,2).
\]
For $x=(u_x,v_x)$ and $y=(u_y,v_y)$ in $\Delta$, put
\begin{equation}\label{distance}
 d(x,y)=\max\{v_x-v_y,\,\mathbf1_{u_x>u_y}\}.
\end{equation}
Each of the two expressions
inside the maximum satisfies the triangle inequality, so $d$ does also.
We have
\begin{equation}\label{d}
 d(o,x)=0,\quad d(x,o)=v_x,\quad d(x,y)=0\ \Longleftrightarrow\ x\le y.
\end{equation}

Let $G$ be the group of finite subsets of $\N$ under symmetric difference,
written additively. Set $\lambda(0)=0$ and $\lambda(g)=1+\max g$ for
$g\ne0$. Write $\pi(g)=\xi_{\lambda(g)}$ and $D(x,y)=d(\pi(x),\pi(y))$
for $x,y\in G$. The map $\pi$ is onto with finite fibres. If
$\lambda(x)>\lambda(g)$ then $\pi(x+g)=\pi(x)$.

\subsection{Coefficients and multiplication}
Take independent commuting indeterminates and put
\[
 B=\mathbb Q[Y_x,Z_i:x\in G,\ i\in\N],\qquad
 S=B\setminus\bigcup_{x\in G}Y_xB,\qquad H=S^{-1}B.
\]
Write $c_x=Y_x$ in $H$. Let $\sigma_g$ translate each subscript of a
$Y$ by $g$ and fix the $Z_i$. This action preserves $S$ and extends
to $H$. The $c_x$ are pairwise nonassociate primes, and removing all
variable factors $Y_x$ from a nonzero polynomial leaves an element of
$S$. Thus every nonzero element of $H$ is a unit times a finite product
of the $c_x$. Each $H/c_xH$ is a field. Indeed, if $Y_x\nmid f$ in
$B$, take $Z_i$ absent from $f$. Then $f+Y_xZ_i$ belongs to $S$,
since divisibility by any $Y_z$ would force it to divide both $f$ and
$Y_x$. This gives a unit representing the residue of $f$.

Define
\begin{align}
 m_{g,h}(x)&=D(x,x+g)+D(x+g,x+g+h)-D(x,x+g+h),\nonumber\\
 C_{g,h}&=\prod_{i\in g\cap h} Z_i\ \prod_{x\in G}c_x^{m_{g,h}(x)}.
 \label{cocycle}
\end{align}
The exponents are nonnegative and vanish when
$\lambda(x)>\max\{\lambda(g),\lambda(h)\}$. In particular the products
are finite. On the direct sum $A=\bigoplus_{g\in G}H e_g$ set
\[
 (r e_g)(s e_h)=r\sigma_g(s)C_{g,h}e_{g+h}.
\]
The identity
\begin{equation}\label{assoc}
 C_{g,h} C_{g+h,k}=\sigma_g(C_{h,k})C_{g,h+k}
\end{equation}
follows by comparing exponents. For $c_x$ both sides give the sum of
the three successive distances along $x,x+g,x+g+h,x+g+h+k$ minus
the distance between the endpoints. For $Z_i$ both count the carries
in adding three bits. Thus $A$ is associative, and $C_{0,g}=C_{g,0}=1$ gives the identity $e_0$, and
we identify $H$ with $He_0$. The rule $e_gc_0=c_ge_g$ shows that $A$
is noncommutative. It is not finitely generated over $\mathbb Q$,
since the supports of finitely many elements generate a finite subgroup
of $G$ and products remain supported in that subgroup.

\begin{lemma}\label{domain}
The ring $A$ is a domain. Every nonzero left or right ideal meets $H$
nontrivially.
\end{lemma}
\begin{proof}
Given two nonzero factors, clear the coefficients of the first by
multiplication on the left by an element of $S$, and those of the
second on the right by an element of $S$. On the right we can take
the product of the $\sigma_g$-translates of the respective denominators
in degree $g$. It suffices to work with polynomial coefficients.

Collect terms as $f(Y)Z^\nu e_g$ and assign them weight
$2\nu+\mathbf1_g$, a finitely supported integer vector ordered by the
largest index of disagreement. This is a translation-invariant total
order. Parity recovers $g$ and then the weight recovers $\nu$.
Weights add under multiplication by the $Z$-factor of
\eqref{cocycle}, since
$\mathbf1_g+\mathbf1_h=\mathbf1_{g+h}+2\mathbf1_{g\cap h}$.
The product of the two highest terms has nonzero polynomial
coefficient and is the unique contribution of highest weight.

Now take $0\ne a\in A$ and a finite subgroup $L$ containing its support.
The subring $A_L=\bigoplus_{g\in L}He_g$ is free of rank $|L|$ on
either side over $H$. Left multiplication by $a$ is an injective right
$H$-linear map on $A_L$. Composing with projection off degree zero
gives a map into a free module of smaller rank. It has a nonzero kernel,
as is seen over the fraction field of $H$ by clearing denominators.
Thus $aA_L\cap H\ne0$. Right multiplication on the left module gives
the other assertion.
\end{proof}

\section{The two regular modules}\label{dimensions}
We recall the finite part of the deviation definition of Krull
dimension \cite{RG,GR}. A poset has deviation at most $-1$ if it has
no distinct comparable elements. For $n\ge0$ it has deviation at most
$n$ if, in every descending sequence, all but finitely many successive
closed intervals have deviation at most $n-1$. The least bound is the
deviation when a finite bound exists. We apply this to submodule
lattices ordered by inclusion. In particular, a nonzero Artinian
module has dimension zero.

\begin{lemma}\label{bounds}
Both ACC and a fixed finite upper bound on deviation pass to subposets
and finite products. For a short exact sequence the middle module
is Noetherian if the ends are, and its Krull dimension is the maximum
of the dimensions of the ends when these are finite.
\end{lemma}
\begin{proof}
For deviation use induction on the bound, observing that product
intervals are products of intervals. In fact any order-preserving map
that is strict on comparable distinct elements transfers an upper bound
from its target to its source, by the same induction. Such maps also
transfer ACC. Given $N\subset M$, send $U\subset M$ to
$(U\cap N,(U+N)/N)$. This map is strict on proper inclusions by the
modular law. The two end lattices occur as intervals, giving equality.
\end{proof}

Write $\mathcal U(P)$ for the upper subsets of a poset $P$, ordered by
inclusion. For $Q\subset P$, upward closure embeds $\mathcal U(Q)$
in $\mathcal U(P)$, since restriction to $Q$ recovers the original set.

\begin{lemma}\label{grid}
The lattices $\mathcal U(\N)$ and $\mathcal U(\Delta)$ satisfy ACC
and have deviations one and two, respectively.
\end{lemma}
\begin{proof}
The nonempty upper subsets of $\N$ are tails. They form an infinite
descending chain with finite intervals between nonempty terms.
For $\Delta$, every infinite sequence has an increasing pair in the
weak sense, by successively taking infinite nondecreasing subsequences
in the two coordinates. A strictly increasing chain of upper sets
would contradict this by choosing a new point at each step.
If an upper set contains $(a,b)$, its complement lies in the union
of the $a$ columns $u<a$ and the finite region $v<b$.
Thus any interval with nonempty lower endpoint embeds, by restriction
outside that endpoint, into a finite product of lattices of upper
sets of subchains of $\N$ and a finite lattice. Its deviation is at
most one. A descending chain can enter the empty set only once, giving
the bound two. Finally, the successive intervals between the sets
$\{u\ge m\}$ and $\{u\ge m+1\}$ are upper-set lattices of the columns
$u=m$, each of deviation one.
\end{proof}

\begin{proposition}\label{cyclic}
For $b\in G$ the right module $A/c_b A$ and the left module $A/A c_b$
are Noetherian of dimensions at most two and one, respectively.
Both bounds are attained at $b=0$.
\end{proposition}
\begin{proof}
Set $\bar b=\pi(b)$. In the right quotient, degree $g$ has coefficients
modulo $c_b$ and right $H$-annihilator $c_{b+g}H$. In the left quotient,
the coefficients in degree $g$ are taken modulo $c_{b+g}$, with the
same ideal as left $H$-annihilator. On either side these are simple
$H$-modules with distinct maximal annihilators. Every $H$-submodule is
a sum of components, since the Chinese remainder theorem isolates
each component of any element of finite support.

Label the component in degree $g$ by $x=\pi(b+g)$.
Right multiplication by $e_h$ carries it to the component labelled
$y=\pi(b+g+h)$ nontrivially exactly when $m_{g,h}(b)=0$.
For left multiplication the test is $m_{h,g}(b+g+h)=0$.
Thus the allowed moves are
\begin{align}
 x\longrightarrow_r y &\iff d(\bar b,x)+d(x,y)=d(\bar b,y),\label{right}\\
 x\longrightarrow_l y &\iff d(y,x)+d(x,\bar b)=d(y,\bar b).\label{left}
\end{align}
Every target degree is obtained by a suitable $h$, and equal labels
communicate in both directions. Hence the submodule lattices identify
with the sets of labels closed under the indicated moves.

For \eqref{right}, partition $\Delta$ by the finitely many values of
$d(\bar b,x)$, bounded by $\max(v_{\bar b},1)$. Within each part, $x\le y$ implies
$x\longrightarrow_r y$. Restriction embeds the lattice into the product
of the upper-set lattices of the parts. At $\bar b=o$ the moves are exactly
the coordinate order. For \eqref{left}, on the tail $v_x,v_y>v_{\bar b}$ the test
reduces to $d(y,x)=v_y-v_x$. This holds precisely when $v_y>v_x$ or
when $v_y=v_x$ and $u_y\le u_x$. This is the enumeration order, and
only finitely many points lie outside the tail. At $\bar b=o$ the same
calculation applies everywhere by \eqref{d}. The assertions follow
from Lemmas~\ref{bounds} and~\ref{grid}.
\end{proof}

\begin{corollary}\label{regular}
The ring $A$ is Noetherian, with $\Kdim(A_A)=3$ and
$\Kdim({}_A A)=2$.
\end{corollary}
\begin{proof}
For a nonzero right ideal $I$ take $0\ne q\in I\cap H$ by
Lemma~\ref{domain}. Factoring $q$ in $H$ gives a finite filtration of
$A/qA$ with factors $A/c_b A$, using the right ideals generated by
successive partial products and cancellation of their common left
factor. Hence $A/I$ is Noetherian of dimension at most two. The same
argument on the left gives the bound one. An ascending chain stabilizes
after passing to the quotient by its first nonzero term, if any.
In a descending chain each interval with nonzero lower endpoint has
the corresponding quotient bound. This gives the asserted upper
bounds for the regular modules. The chains of powers $c_0^n A$ and
$A c_0^n$ have successive factors isomorphic to the two quotients
at $b=0$ in Proposition~\ref{cyclic}, proving the lower bounds.
\end{proof}

\section{Divisibility conditions for principal right ideals}
From now on all modules are right modules unless specified otherwise.
Fix $b\in G$ and put $t=c_0$. We use
the homogeneous elements
\[
 a_b(y,n)=c_b^n e_{b+y},\qquad y\in G,\quad n\in\N.
\]
In particular $a_b(b,1)=c_b$. The identity
\begin{equation}\label{shift}
 a_b(y,n)\sigma_y(s)=\sigma_b(s)a_b(y,n)\qquad(s\in H)
\end{equation}
keeps track of the side on which we clear denominators.
Every right ideal $I$ containing $c_b$ has a finite generating list
of this form. Indeed, by the component description in
Proposition~\ref{cyclic}, $I$ is generated by $c_b$ and all the $e_g$
whose components occur in $I/c_bA$. Apply Corollary~\ref{regular}.

\subsection{A change of coordinates}
For arbitrary $b,y\in G$ define, initially in the fraction field of $H$,
\[
 W_{by}=t^{D(b,0)-D(y,0)}\sigma_b(C_{b+y,y}).
\]
Since $\sigma_b$ sends $c_b$ to $t$, the exponent of $t$ in the
second factor is
\[
 m_{b+y,y}(b)=D(b,y)+D(y,0)-D(b,0).
\]
It follows that
\begin{equation}\label{W}
 W_{by}=t^{D(b,y)}w_{by},\qquad w_{by}\in H,\quad t\nmid w_{by}.
\end{equation}
We do not assume $w_{by}$ is a unit. For $X=\sum_g X_g e_g$ put
\[
 P_b(X)_y=W_{by}\sigma_b(X_{b+y}).
\]
This defines an additive injection into the finitely supported rows
$H^{(G)}$. By \eqref{assoc} with indices $b+y,y+z,z$,
\[
 W_{by}W_{yz}=\sigma_b(C_{b+y,y+z})W_{bz}.
\]
Consequently
\begin{align}
 P_b(\sigma_b(s)X)&=sP_b(X),\nonumber\\
 P_b(a_b(y,n)X)&=t^{n+D(b,y)}w_{by}P_y(X).
 \label{multiply}
\end{align}
Indeed, the coefficient of $e_{b+z}$ before applying
$P_b$ is $c_b^n\sigma_{b+y}(X_{y+z})C_{b+y,y+z}$.

For $x\in\Delta$ and $h\in\N$ put
\[
 \Row(x,h)=\bigoplus_{z\in G}t^{h+d(x,\pi(z))}H\ \subset H^{(G)}.
\]
Associate to $a=a_b(y,n)$ the label $(x,h)=(\pi(y),n+D(b,y))$.
Precisely the labels with $h\ge d(\pi(b),x)$ occur, by surjectivity
of $\pi$.

\begin{lemma}\label{clear}
For $a$ with label $(x,h)$ and $X\in A$ we have
\[
 X\in aA\quad\Longrightarrow\quad P_b(X)\in\Row(x,h)
 \quad\Longrightarrow\quad
 \sigma_b(s)X\in aA\ \text{for some }s\in H\setminus tH.
\]
If $X$ ranges over the image of a right linear map $F:M\to A$
with $M$ finitely generated, and $P_b(F(M))\subseteq\Row(x,h)$,
then a single such $s$ suffices and $\sigma_b(s)F=a\psi$ for a right
linear map $\psi:M\to A$.
\end{lemma}
\begin{proof}
The first implication follows from \eqref{W} and \eqref{multiply}.
For the second, write $P_b(X)=t^h r$ with $r\in\Row(\pi(y),0)$.
Take $s_0$ to be the product of $w_{yz}$ over the support of $r$.
Then $W_{yz}$ divides $s_0r_z$ for every $z$. Setting
$Q_{y+z}=\sigma_y(s_0r_z/W_{yz})$ gives $P_y(Q)=s_0r$.
By \eqref{multiply} and injectivity, $\sigma_b(s_0w_{by})X=aQ$.
The multiplier is outside $tH$ by primality.
For the last assertion take the product of the multipliers for a
finite generating set. Equation~\eqref{shift} shows that extra factors
preserve $aA$ under left multiplication by their $\sigma_b$-images.
Division on the left by $a$ on its image is right linear by cancellation.
\end{proof}

\subsection{A common pair of indices}
\begin{lemma}\label{intersection}
Let $a_i=a_b(y_i,n_i)$ have labels $(x_i,h_i)$ for $i$ in a finite
set $E'$ of size at least two. Write $R_i=\Row(x_i,h_i)$.
Choose $m$ maximizing $(h_i,u_{x_i})$ lexicographically, and then
$j\ne m$ minimizing $h_i+v_{x_i}$ among the remaining indices.
There is an element $a_*=a_b(y_*,n_*)$ with row $R_*$ such that
\[
 R_m\cap\sum_{i\ne m}R_i=R_m\cap R_j=R_* .
\]
\end{lemma}
\begin{proof}
For any $i\ne m$ and $p\in\Delta$,
\[
 h_i+\mathbf1_{u_{x_i}>u_p}\le h_m+\mathbf1_{u_{x_m}>u_p}.
\]
Indeed, a strict inequality of heights absorbs the possible extra
one, and for equal heights we use the choice of $m$. Hence
\begin{align*}
 \max\{h_m+d(x_m,p),h_i+d(x_i,p)\}&=h_m+d(z_i,p),\\
 z_i&=(u_{x_m},\max\{v_{x_m},v_{x_i}+h_i-h_m\}).
\end{align*}
Thus $R_m\cap R_i=\Row(z_i,h_m)$. Since $z_i\ge x_m$, the triangle
inequality gives $d(\pi(b),z_i)\le d(\pi(b),x_m)\le h_m$.
These intersections therefore all come from admissible labels.
The choice of $j$ gives $z_j\le z_i$ for all $i\ne m$, so the
intersection with $R_j$ contains all the others. Finally, intersection
distributes over the indicated sum coordinatewise because the ideals
$t^kH$ are totally ordered and the rows have finite support.
Take $\pi(y_*)=z_j$ and $n_*=h_m-D(b,y_*)$.
\end{proof}

\section{Projectivity of the relation module}\label{elimination}
\begin{proposition}\label{projective}
Let $I$ be a right ideal containing $c_b$. Choose a finite generating
list $a_i=a_b(y_i,n_i)$ as above, indexed by $E$. Let
$\varphi:F=\bigoplus_{i\in E}U_i A\to A$ send $U_i$ to $a_i$.
Then $K=\ker\varphi$ is projective.
\end{proposition}
\begin{proof}
The module $K$ is finitely generated by Corollary~\ref{regular}.
Fix a lift $\widetilde c\in F$ of $c_b$ under $\varphi$.

For any subset $E'\subseteq E$ and homomorphisms $f_i:K\to A$ of
right $A$-modules satisfying $\sum_{i\in E'}a_if_i=0$, we claim
that there are finitely many elements $\kappa_\nu\in K$ and right
$A$-linear maps $h_\nu:K\to A$ such that
\begin{equation}\label{target}
 T(k)=\sum_{i\in E'}U_i f_i(k)=\sum_\nu\kappa_\nu h_\nu(k)
 \qquad(k\in K).
\end{equation}
The $\kappa_\nu$ may depend on $E'$ and on the maps $f_i$, but not on
$k$. We write products with maps for pointwise left multiplication.
We induct on $|E'|$. If $|E'|\le1$, then $T=0$ by cancellation.

\smallskip\noindent\emph{Reducing one coordinate.}
Choose $m,j,a_*$ as in Lemma~\ref{intersection} for the indices in
$E'$. For every $k\in K$ the relation gives
\[
 P_b(a_m f_m(k))\in R_m\cap\sum_{i\in E',\, i\ne m}R_i=R_* .
\]
Since $K$ is finitely generated, Lemma~\ref{clear} gives a single
$s_0\in H\setminus tH$ and a right $A$-linear map $\gamma:K\to A$
with $\sigma_b(s_0)a_m f_m=a_*\gamma$. Also
$P_b(a_*)\in R_m\cap R_j$. Clearing for both generators and using
\eqref{shift} to combine the multipliers gives $r\in H\setminus tH$
and $u_0,v_0\in A$ such that
\[
                  \sigma_b(r)a_*=a_m u_0=a_j v_0.
\]
Choose $w\in H$ with $s=s_0rw\equiv1\pmod{tH}$, possible since $H/tH$
is a field. Put
\[
 \ell_i=\sigma_{y_i}(s),\quad u=\sigma_{y_m}(w)u_0,\quad
 v=\sigma_{y_j}(w)v_0.
\]
Then $a_m u=\sigma_b(wr)a_*=a_j v$ and
$a_m\ell_m f_m=\sigma_b(s)a_m f_m=\sigma_b(wr)a_*\gamma=a_m u\gamma$.
Cancelling $a_m$ in the latter equality gives the second identity in
\begin{equation}\label{pair}
             a_m u=a_j v,\qquad \ell_m f_m=u\gamma .
\end{equation}

\smallskip\noindent\emph{Correcting the multiplier.}
For $i\in E'$ write
\[
 a_i-a_i\ell_i=(1-\sigma_b(s))a_i=c_b q_i ,
\]
which is possible since $1-s\in tH$ and $\sigma_b(t)=c_b$.
Summing after multiplication by $f_i$ gives
$c_b\sum_{i\in E'}q_i f_i=0$, whence $\sum_{i\in E'}q_i f_i=0$.
Set
\[
 \kappa_i=U_i-U_i\ell_i-\widetilde c\,q_i\in K,\qquad
 \eta=U_m u-U_j v\in K .
\]
The lift $\widetilde c$ need not be supported on $E'$. Its contribution
cancels in the sum. Define $f'_i=\ell_i f_i$ for $i\ne m,j$ in $E'$
and $f'_j=\ell_j f_j+v\gamma$. From \eqref{pair} we obtain
\[
 T=\sum_{i\in E'}\kappa_i f_i+\eta\gamma+
                 \sum_{i\in E'\setminus\{m\}}U_i f'_i .
\]
Since $\varphi\circ T=0$ and $\kappa_i,\eta\in K$, applying $\varphi$
gives $\sum_{i\in E'\setminus\{m\}}a_if'_i=0$. The induction hypothesis
therefore applies to $E'\setminus\{m\}$ and the maps $f'_i$.
This proves \eqref{target}.

Finally take $E'=E$ and restrict the coordinate projections of $F$
to $K$. Then \eqref{target} gives $k=\sum_\nu\kappa_\nu h_\nu(k)$ for
every $k\in K$. Thus $k\mapsto(h_\nu(k))_\nu$ splits the map from
a finite free module to $K$ with columns $\kappa_\nu$.
\end{proof}

\section{Global dimension}
\begin{proposition}\label{upper}
Every right $A$-module has projective dimension at most two.
\end{proposition}
\begin{proof}
For $I$ containing some $c_b$, Proposition~\ref{projective} gives a
projective resolution $0\to K\to F\to A\to A/I\to0$.
For an arbitrary nonzero right ideal take a product of primes $c_b$
in $I$ by Lemma~\ref{domain}, removing any unit on the right.
Induct on its length, the empty product giving $I=A$. Write the
product as $c_b\rho$, where $\rho$ is the product of the remaining
primes. Put $J=\{r\in A:c_b r\in I\}$. There is an exact sequence
\[
 0\longrightarrow A/J\xrightarrow{\ r+J\mapsto c_b r+I\ }A/I
   \longrightarrow A/(I+c_b A)\longrightarrow0 .
\]
The left term has projective dimension at most two by induction since
$\rho\in J$, and the right term has the same bound by the first case.
The same follows for the middle term. The case $I=0$ is immediate.

For completeness, given any right module $N$, form an exact sequence
$0\to N\to E^0\to E^1\to L\to0$ with the $E^i$ injective.
For every right ideal $I$ we have
$\operatorname{Ext}^1_A(A/I,L)\cong\operatorname{Ext}^3_A(A/I,N)=0$.
Baer's criterion makes $L$ injective. Thus
$\operatorname{Ext}^3_A(M,N)=0$ for all $M,N$, as required.
\end{proof}

\begin{proposition}\label{lower}
Choose $g_1,g_2,g_3\in G$ with images $(0,2),(1,1),(1,2)$,
respectively, under $\pi$. Then $A/(e_{g_1}A+e_{g_2}A)$ has projective
dimension two.
\end{proposition}
\begin{proof}
Write $I=e_{g_1}A+e_{g_2}A$. The two incomparable points $\pi(g_1)$
and $\pi(g_2)$ are both below $\pi(g_3)$. Put
\begin{align*}
 \theta &=\sigma_{g_1}(C_{g_2,g_2+g_3})e_{g_1+g_3},\\
 \theta'&=\sigma_{g_2}(C_{g_1,g_1+g_3})e_{g_2+g_3}.
\end{align*}
Then $e_{g_1}\theta=e_{g_2}\theta'=C_{g_2,g_2+g_3}C_{g_1,g_1+g_3}e_{g_3}$.
Suppose $I$ is projective and choose a section of
$A^2\to I$, $(a,b')\mapsto e_{g_1}a+e_{g_2}b'$.
Let its values at $e_{g_1},e_{g_2}$ be $(\alpha,\beta)$ and
$(\alpha',\beta')$. We obtain
$e_{g_1}\alpha+e_{g_2}\beta=e_{g_1}$ and $\alpha\theta=\alpha'\theta'$.
In degree $g_1$ the first equation reads
\[
 \sigma_{g_1}(\alpha_0)+\sigma_{g_2}(\beta_{g_2+g_1})C_{g_2,g_2+g_1}=1 .
\]
Since $m_{g_2,g_2+g_1}(0)=D(g_2,g_1)=1$, reducing modulo $c_0$
gives $c_{g_1}\nmid\alpha_0$. In degree $g_1+g_3$ the second equation reads
\[
 \alpha_0\sigma_{g_1}(C_{g_2,g_2+g_3})
  =\alpha'_{g_1+g_2}\sigma_{g_1}(C_{g_1,g_1+g_3})C_{g_1+g_2,g_2+g_3}.
\]
Now $m_{g_2,g_2+g_3}(0)=0$, whereas
\[
 m_{g_1+g_2,g_2+g_3}(g_1)=D(g_1,g_2)+D(g_2,g_3)-D(g_1,g_3)=1 .
\]
Hence $c_{g_1}$ divides the right side and does not divide the left.
This contradiction proves that $I$ is not projective. The sequence
$0\to I\to A\to A/I\to0$ and Proposition~\ref{upper} give the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Combine Lemma~\ref{domain}, Corollary~\ref{regular} and
Propositions~\ref{upper} and~\ref{lower}.
\end{proof}

\begin{remark}\label{leftgl}
For a Noetherian ring the two global dimensions agree. In the present
case one can see the needed finiteness directly. In a resolution of a
cyclic left module by finite free modules the second syzygy is flat by
dimension shifting for $\operatorname{Tor}$ and Proposition~\ref{upper}.
It is finitely presented by left Noetherianity, hence projective.
The same Baer argument on the left gives left global dimension at most
two, and reversing sides rules out a smaller value. This observation
is independent of the direct proof of the right-hand bound.
\end{remark}

\begin{remark}\label{auslander}
The ring $A$ fails the Auslander condition. Indeed, by
Proposition~\ref{upper} and Remark~\ref{leftgl}, the injective
dimensions of the two regular modules are at most two. If $A$
satisfied the Auslander condition, it would be Auslander--Gorenstein.
The bound of Roos in \cite[Corollary~1.3]{ASZ} would then imply
$\Kdim(A_A)\le2$, contradicting Corollary~\ref{regular}.
In particular, $A$ is not Auslander-regular.
\end{remark}

\paragraph{Scope of formal verification.}
The Lean theorem \texttt{RingResearch.GD.counterexample} establishes
the domain and Noetherian assertions, both module Krull dimensions,
right global dimension two and the existence of a cyclic witness.
The proof was checked locally with Lean~4.36.0 and Mathlib revision
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.
In the single-file source \texttt{GD6Single.lean},
\texttt{KrullLE} and \texttt{KrullEq} use successive quotients of
descending chains. The theorem \texttt{krullEq\_iff} identifies
this definition with deviation of the submodule lattice.
Right modules are left modules over the opposite ring.
The definition \texttt{rightGlobal} takes the supremum of Mathlib's
\texttt{projectiveDimension} over these modules. The statement
does not specify the number of generators of the witness ideal.
The arguments about the opposite ring, the direct product and
Remarks~\ref{leftgl} and~\ref{auslander} are separate from the
formal verification.

\paragraph{Use of AI.}
Riki Kase selected the problem and directed the investigation.
OpenAI's ChatGPT and Codex were used to develop the construction and
proofs, to prepare and check the Lean formalization, and to draft and
revise the English manuscript. Anthropic's Claude was used to review
the manuscript and suggest revisions. Responsibility for the content
rests with the author.

\end{document}